\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{316649}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Two searches for a robust tree center},pdfauthor={Jaden Wong},pdfsubject={Locating a point near every possible surviving hull}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Discrete geometry}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Two searches for a\\robust tree center\par}
\vspace{.55em}
\noindent{\Large Locating a point near every possible surviving hull\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05C12}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Each observation on a metric tree is known only to lie in a specified subtree. An adversary can place the observations independently and delete some of them at a bounded total cost. We seek a point as close as possible to the convex hull of every surviving sample. A farthest surviving hull can be found by summing the costs of regions missing each rooted subtree. We combine this test with the classical two-search principle for explicit subtree families. The algorithm returns the optimum radius, a center, and two outcomes certifying the answer. For explicitly listed connected regions the running time is linear in the tree and the total size of the lists. We also give the entire worst-distance function, a criterion for the zero-radius case, and a way to compute a budget threshold for a proposed center.
\end{abstract}

\section{Choosing a location before the observations}

Consider a junction with three roads of lengths $3,5,7$. At each outer end there is one fixed observation. A fourth can be anywhere on the network. The three fixed observations cost $2,2,1$ to delete in that order. The mobile observation costs $3$. Our loss is the distance from a chosen location to the smallest connected set containing all surviving observations.

With deletion budget two, the junction has loss zero in every outcome. At budget three the best location moves one unit down the road of length five. At budget four it moves to the road of length seven. The two positive optimal losses are four and six. The most useful witnesses are pairs of outcomes which force the location to compromise. We will recover these pairs without listing the family of outcomes.

\lead{Model}
Let $T$ be a finite tree with positive real edge lengths, including the interiors of its edges. Denote by $[u,v]$ its unique closed path from $u$ to $v$ and by $d$ its path metric. A subtree is a nonempty closed connected subset. Such a set contains the path between any two of its points. We use $d(x,A)$ for the minimum distance to $A$, and $d(A,H)$ for the minimum distance between sets. All sets for which these minima are used are compact.

Observation $i$ has a nonempty uncertainty subtree $U_i$ with endpoints at vertices, and a positive deletion cost $c_i$. Subdivision permits additional endpoints to be included. The budget $B$ satisfies
\[
             0\le B<C,\qquad C=\sum_{i=1}^s c_i .
\]
An outcome chooses a set $D$ with $\sum_{i\in D}c_i\le B$ and a point $u_i\in U_i$ for each $i\notin D$. Denote the convex hull of these points by $H$. A singleton has itself as hull. Write $\mathcal H$ for the family of such hulls. Our target is
\[
        F(x)=\sup_{H\in\mathcal H}d(x,H),
        \qquad R=\min_{x\in T}F(x).
\]
The cost constraint keeps every hull nonempty. The model permits all surviving observations to coincide.

\lead{Relation to location problems}
Puerto, Tamir, Mesa and P\'erez-Brito \cite[Sections 1 and 3]{center} give a linear-time center algorithm for an explicit family of subtree customers. In the unweighted case without addends they select a farthest subtree and then a subtree farthest from the first. The underlying two-search principle is classical. Our focus is how to evaluate a search on an implicit family using the cost of forcing a branch. We give a self-contained argument using point queries, including the case of a common intersection. Each feasible deletion and placement makes a new customer. Imprecise points specified by regions also occur in geometric optimization, for instance in the extremal planar hull problems of L\"offler and van Kreveld \cite{hulls}. Here the decision is a single location chosen before the uncertainty resolves. We use elementary tree geometry to turn an implicit family into two explicit witnesses. The distinction between a positive optimum and a common intersection will be essential.

\section{A two-query principle}

For an arbitrary family $\mathcal A$ of subtrees put
\[
       D_*=\sup_{A,H\in\mathcal A} d(A,H).
\]
Assume the supremum is attained and that a farthest subtree exists from each query point. Both assumptions hold for our outcomes. We will prove this below. A query at $x$ returns the nearest point of a farthest subtree, together with that subtree. Denote the point by $p(x)$. Ties between farthest subtrees are unrestricted.

\begin{thm}[Two queries]\label{main}
From any $x_0\in T$ set $p=p(x_0)$ and $q=p(p)$. Then
\[
             d(p,q)=D_*,\qquad R=D_*/2 ,
\]
where $R$ refers to the family $\mathcal A$. If $p\ne q$, the midpoint $z$ of $[p,q]$ is the unique center and
\begin{equation}\label{positive}
     F(x)=D_*/2+d(x,z)=\max\{d(x,p),d(x,q)\}.
\end{equation}
The two returned subtrees are at distance $D_*$. If $p=q$, the family has a nonempty common intersection $K$, the point $p$ belongs to $K$, and $F(x)=d(x,K)$ for all $x$.
\end{thm}

In the zero case two query points still produce a center. They need not describe the whole set of centers. For example, a family consisting of one nontrivial segment has distance zero everywhere along that segment.

\subsection{Nearest points and intersections}

For a subtree $A$ and a point $x$, a nearest point $a$ exists by compactness. Every path from $x$ to $A$ first enters it at $a$. Indeed, if two paths entered at different points, the branch where they diverge would lie on the path between their entry points, hence inside $A$. This proves uniqueness as well. Call $a$ the gate of $x$ in $A$. In particular, if $y\in A$ then
\[
                      d(x,y)=d(x,a)+d(a,y).
\]

Two disjoint subtrees have a unique shortest connecting segment. To see the separation property directly, take a minimizing pair $u\in A,v\in H$. Neither subtree meets the open segment $(u,v)$. Every interior point separates $A$ from $H$ because the two subtrees are connected and lie on the respective sides. Thus every path joining the sets contains $[u,v]$, which also implies uniqueness. We call this segment the bridge.

\begin{lem}[Intersection property]\label{helly}
A pairwise intersecting family of subtrees of a finite metric tree has a common point.
\end{lem}
\begin{proof}
For a finite family root the tree at any $x$. Take the deepest gate $a$ among the members and let $A$ realize it. For each other $H$ take $y\in A\cap H$. Both gates occur on $[x,y]$, the gate of $H$ no later than $a$. Therefore $a\in H$. For an infinite family apply the finite result and compactness of the tree to the family of closed sets.
\end{proof}

The closed radius-$r$ neighborhood of a subtree is connected, since every point of the neighborhood is joined to its gate by a path in the neighborhood. Two such neighborhoods intersect if and only if the underlying sets are at distance at most $2r$. One direction follows from the triangle inequality and the other by taking a midpoint. Lemma~\ref{helly} now shows that the least common radius is $D_*/2$.

\subsection{The shape of the loss}

Suppose first $D_*>0$. Choose subtrees $A,H$ realizing $D_*$ with bridge $[u,v]$. Write $r=D_*/2$ and let $z$ be its midpoint. Any point within $r$ of both sets has to be $z$. The sum of its distances to them is at most $2r$, while the path between its two gates contains the bridge of length $2r$. Thus both distances equal $r$ and the point bisects the bridge. The intersection argument shows $d(z,L)\le r$ for every $L$.

Deleting $z$ separates $A$ and $H$ into two different directions. From any $x$, at least one of these two subtrees can be reached only through $z$, with the case $x=z$ immediate. Consequently
\[
  r+d(x,z)\ \le\ \max\{d(x,A),d(x,H)\}
   \ \le\ F(x)\ \le\ d(x,z)+r .
\]
This gives a formula for the entire loss using any diametral bridge.

Now take a farthest subtree $L$ at $x_0$, and let $p$ be its gate. Let $y$ be the gate of $z$ in $L$. Then
\[
  r+d(x_0,z)=d(x_0,p)\le d(x_0,y)
          \le d(x_0,z)+d(z,y)\le d(x_0,z)+r .
\]
Every inequality is tight. The uniqueness of the nearest point gives $p=y$, so $d(z,p)=r$. Evaluating the loss at $p$ yields $2r$, as asserted for the two queries. The same argument for the second gate gives $d(z,q)=r$. Thus $[p,q]$ passes through $z$ with endpoints at equal distances. Splitting at $z$ gives the maximum formula in \eqref{positive}.

For completeness let $M$ be the second returned subtree. Since $p$ and $q$ are the respective gates of $z$ in $L$ and $M$, all paths from $z$ to these subtrees go through those points. They occupy distinct components away from $z$. Their bridge is $[p,q]$. This proves the claimed certificate even when a query has several valid answers.

\subsection{Common intersections}

If $D_*=0$, compactness makes the subtrees pairwise intersecting. Let $K$ be their intersection. Choose $y\in K$. Every gate from $x$ lies on $[x,y]$. The gate $p(x)$ for a farthest subtree lies at least as far along this path as every other gate. It belongs to every subtree, since each contains the segment from its own gate to $y$. Hence $p(x)\in K$ and $F(x)=d(x,K)$. A second query there returns the same point. This completes the proof of Theorem~\ref{main}.

\section{Finding a farthest outcome}

The outcome family satisfies the attainment assumptions. For fixed survivors the space of placements is a finite product of compact sets. Moving each point by at most $\epsilon$ moves the hull by at most $\epsilon$ in Hausdorff distance. Indeed, the $\epsilon$-neighborhood of the old hull is connected and contains all new points, hence contains their hull. Interchanging old and new gives the reverse inclusion. Distances from a point or between two hulls therefore vary continuously. Finally the number of survivor sets is finite.

Root the tree at a vertex $x$, subdividing there if necessary. Let $T_v$ be the closed subtree consisting of $v$ and all its descendants. Set
\[
       L_x(v)=\sum_{i:U_i\cap T_v=\varnothing} c_i.
\]
The root always has $L_x(x)=0$. These numbers are nondecreasing along a path away from the root.

\begin{thm}[Rooted test]\label{rooted}
For each root $x$,
\[
                 F(x)=\max_{v:\,L_x(v)\le B}d(x,v),
\]
where the maximum is over vertices. Any maximizing vertex is a valid response to a query in Theorem~\ref{main}. A witnessing outcome deletes precisely the observations counted in $L_x(v)$ and places each survivor anywhere in $U_i\cap T_v$.
\end{thm}
\begin{proof}
A feasible $v$ permits the stated outcome. All surviving points and hence their hull lie below $v$, giving distance at least $d(x,v)$.

Conversely, let $a$ be the gate of $x$ in any realized hull. The paths to all surviving observations pass through $a$. If $a$ is a vertex then each survivor's region meets $T_a$, so $L_x(a)\le B$. If $a$ lies in an open edge, let $v$ be that edge's lower endpoint. Every surviving observation lies below $v$ or in the edge between $a$ and $v$, including possibly $a$ itself. Any uncertainty subtree meeting the open edge contains the whole edge, by the endpoint convention. Thus every survivor's region meets $T_v$ and $d(x,v)>d(x,a)$. This proves the upper bound. In the first construction at a maximizing vertex, the distance cannot strictly exceed the maximum. All paths into $T_v$ pass through $v$, so the gate of the constructed hull is exactly $v$.
\end{proof}

The choice of \emph{intersection} in the test encodes the order of decisions. The adversary needs one suitable placement for each survivor. Requiring a whole uncertainty region to lie below $v$ would answer a different question about forcing a branch against all placements.

\section{Linear time with explicit regions}

Suppose the input lists the vertices of each connected $U_i$. Write $N$ for the number of tree vertices and $M=\sum_i |V(U_i)|$. The induced edges of a region are determined by its vertex list. Evaluating $L_x(v)$ for all $v$ by direct intersection tests would repeat much of the work.

\begin{lem}[Vertex and edge charges]\label{charges}
Root the tree at $x$. Give each listed vertex of $U_i$ a charge $+c_i$. For each edge of $U_i$ give its endpoint closer to the root an additional charge $-c_i$. If $a(u)$ is the total charge at vertex $u$, then
\[
                     C-L_x(v)=\sum_{u\in T_v} a(u),
\]
where the sum on the right is over vertices.
\end{lem}
\begin{proof}
A charged edge is counted in the descendant sum exactly when both endpoints are descendants of $v$, since the charge is at the parent. The contribution for region $i$ is $c_i$ times the number of vertices minus the number of edges in $U_i\cap T_v$. A nonempty intersection is a tree because both sets contain the path between any two common points. Its vertex count exceeds its edge count by one. An empty intersection contributes zero.
\end{proof}

The subtraction must occur at the parent. For a single edge with uncertainty equal to the entire edge, subtracting at the child would report no available observation at the child, although the observation can be placed there.

\begin{cor}
Two searches find the center and radius in $O(N+M)$ time and $O(N)$ extra working space, excluding the input and listed outcomes. The edge lengths and costs use unit-cost arithmetic and comparisons.
\end{cor}
\begin{proof}
Start at an existing vertex. One traversal records parents, depths and an order for processing children before parents. For each region label its vertices in a temporary array with its own index. A second pass over that region recognizes internal edges by testing whether the parent has the same label. Update the charges in these two passes. The descendant sums take one traversal, followed by a scan for a deepest feasible vertex. The second root is already a vertex by Theorem~\ref{rooted}. Repeat, then walk along the path between answers to locate its midpoint by length. To output placements, record entry and exit times in each rooted traversal, allowing a constant-time descendant test. Scan each region for its first available vertex. A deleted region has none. All these scans cost $O(N+M)$ in total.
\end{proof}

\section{Budgets and missing observations}

Fix a proposed center $x$ and a tolerated loss $\rho\ge0$. The smallest deletion cost that forces loss strictly above $\rho$ is
\begin{equation}\label{threshold}
    \beta_x(\rho)=\min_{d(x,v)>\rho} L_x(v),
\end{equation}
where the minimum of an empty list is $+\infty$ and a cost of $C$ is infeasible. In particular $F(x)\le\rho$ precisely when $B<\beta_x(\rho)$ for budgets below $C$. This follows by applying the rooted test in both directions. The strict comparison on the distance is necessary for a closed loss bound. Sorting vertices by distance and computing suffix minima yields the entire threshold function in $O(N\log N+M)$ time.

The zero-radius case admits a local test that works at arbitrary points without choosing a permanent root. For each component $V$ of $T\setminus\{x\}$ put
\[
              b(V)=\sum_{i:U_i\cap V=\varnothing}c_i .
\]
Then $x$ belongs to every possible hull if and only if $b(V)>B$ for every component. A hull missing $x$ lies in one component. Conversely all survivors can be placed in a component as soon as the cost of deleting those unable to enter it fits the budget. The test handles a singleton tree by vacuous truth. With unit costs, a component meeting at least $s-B$ uncertainty sets is a witness against a common point.

\subsection{The three roads revisited}

Let $o$ be the junction and $a,b,c$ the endpoints in order of increasing road length. The mobile observation meets every branch. At the root $o$ the three nonroot costs $L_o$ are $3,3,4$. At budgets zero through two, no branch is feasible and every hull contains $o$. At budget three choose $p=b$, since $b$ is farther than $a$. From $b$, the endpoint $a$ is feasible at distance eight. The longer path to $c$ is excluded by cost four. The midpoint lies on $[o,b]$ at distance one from $o$. At budget four the first search selects $c$ and the second selects $b$ at distance twelve. The midpoint now lies on $[o,c]$ at distance one from $o$.

\begin{center}
\begin{tabular}{ccccc}
\toprule
Budget & First gate & Second gate & Radius & Loss at $o$\\
\midrule
$0\le B<3$ & $o$ & $o$ & 0 & 0\\
$3\le B<4$ & $b$ & $a$ & 4 & 5\\
$4\le B<8$ & $c$ & $b$ & 6 & 7\\
\bottomrule
\end{tabular}
\end{center}
The two positive-radius rows can be certified by singleton hulls. Erase the two unwanted fixed observations and place the mobile one at the retained endpoint. No single outcome has to realize both endpoints. The certificate compares two possible futures.

\section{A certificate on a single path}

There is an alternative description when the question concerns every budget at once. Fix an oriented path $P$ between two different leaves. Identify it with $[0,L]$ and let $\pi$ send each point to the coordinate of its gate in $P$. For every observation compute
\[
          l_i=\min_{u\in U_i}\pi(u),\qquad
          h_i=\max_{u\in U_i}\pi(u).
\]
For a proposed cut $t$ define
\[
     A_P(t)=\sum_{l_i>t} c_i,\qquad
     Z_P(t)=\sum_{h_i<t} c_i .
\]
These are the prices of forcing all surviving observations to project weakly left or weakly right of $t$, respectively. Equality costs nothing, since either closed side can include a point on the cut. For a fixed $B<C$ put
\[
   a_P=\min\{t:A_P(t)\le B\},\qquad
   b_P=\max\{t:Z_P(t)\le B\}.
\]
It suffices to search $t$ among projected endpoints. For unit costs and integral budget, $a_P$ is the $(B+1)$st largest $l_i$ and $b_P$ the $(B+1)$st smallest $h_i$.

\begin{thm}[Opposing outcomes]
If $T$ has at least two vertices, then
\[
               2R=\max_{P}\max(0,b_P-a_P).
\]
Moreover, the smallest budget at which the optimal radius exceeds a specified $\rho\ge0$ is
\[
       \min_{\substack{P,\,s,t\in[0,L(P)]\\t-s>2\rho}}
                  \max\{A_P(s),Z_P(t)\},
\]
where values at least $C$ and empty minima signify impossibility.
\end{thm}
\begin{proof}
Projection onto a path cannot increase distances, since a route between different projections must traverse the intervening segment. The preimage of either closed side of a cut is connected. Thus independently choosing a left outcome at $a_P$ and a right outcome at $b_P$ forces their hulls to be at distance at least $b_P-a_P$. This proves one inequality.

For a positive diameter take a bridge $[u,v]$ realizing it. Extend the bridge in both directions to leaves, stopping when an endpoint is already a leaf. The first subtree projects entirely at or before $u$, and the second entirely at or after $v$. Otherwise one of the subtrees would enter the open bridge. Their two deletion sets show that the corresponding prices are affordable. Hence $b_P-a_P\ge d(u,v)$. If the diameter is zero the first inequality suffices.

Finally, two outcomes are available at budget $B$ exactly when the larger of their two prices is at most $B$. The same path argument applied to the strict distance threshold proves the last assertion. For any feasible cut pair one may move the left cut down to the largest surviving lower endpoint and the right cut up to the smallest surviving upper endpoint without increasing either price. Thus strict separation does not cause a nonattainment problem.
\end{proof}

The maximum of the two prices is essential. On a segment with one fixed observation at each end and unit costs, either singleton outcome costs one. The optimal radius already reaches half the segment length at budget one. Adding the two prices would require erasing both observations in a single outcome, which is forbidden. Sorting the projected endpoints along each leaf path gives a direct description of the radius curve in terms of finitely many step functions. This approach trades the linear cost of a single query budget for a list of explicit changes as the budget varies.

\section{Where the assumptions enter}

\lead{Disconnected lists}
Suppose instead each observation is restricted to a finite nonempty list of vertices, with no connectedness assumption. The rooted test remains correct. The vertex and edge cancellation may fail since it now counts components. A replacement uses lowest common ancestors. Sort the allowed vertices of one observation in depth-first entry order, obtaining $v_1,\dots,v_h$. Add $c_i$ at each $v_j$ and subtract $c_i$ at the lowest common ancestor of each consecutive pair $v_j,v_{j+1}$ for $1\le j<h$.

Indeed, those listed vertices lying below a fixed $v$ form a consecutive sublist. A pair's lowest common ancestor lies below $v$ exactly when both entries lie below $v$. A sublist of size $t>0$ thus receives $t$ positive and $t-1$ negative charges. A missing sublist gives zero. This proves the replacement and yields an $O((N+M)\log(2N))$ implementation by sorting and binary lifting. In the latter method store ancestors at powers of two for each vertex. To find the lowest common ancestor, equalize depths, then lift both vertices by decreasing powers whenever their resulting ancestors differ. Their common parent is the answer unless equalization has already made the vertices equal. Each query costs $O(\log(2N))$.

\lead{Dependent placements}
Consider a unit segment and two observations with the entire segment as each uncertainty region. With no deletions the independent model allows both points at either endpoint, forcing radius $1/2$. Impose the joint rule that their coordinates sum to one. Every hull now contains the midpoint, so the optimum drops to zero. The geometric two-query theorem continues to apply. The test for realizing all survivors in the same branch must reflect the joint rule.

\lead{Vertex centers}
If the center must be a vertex and $D_*>0$, \eqref{positive} shows that either endpoint of the edge containing $z$ nearest to $z$ is optimal, with ties allowed. When $D_*=0$ the first gate from a vertex is already a vertex for the stated model. In particular one must account for the full edge lengths when converting a continuous optimum to a discrete one.

\section{Finite verification}

The ancillary program \texttt{anc/check.py} enumerates all connected vertex sets of a four-vertex path of lengths $1,3,2$ and a three-leaf star of lengths $1,2,4$. The respective counts are $10$ and $11$. It takes all multisets of three such regions in a fixed order, using costs $(1,1,1)$ and $(1,2,3)$ in that order. The latter test uses one assignment of costs per ordered representative. For every integer budget below the total it constructs the actual surviving vertex hulls by enumerating placements and survivor sets. This gives
\[
       9\left(\binom{12}{3}+\binom{13}{3}\right)=4554
\]
instances. The program compares the rooted oracle with direct distances, checks the two queries from every vertex, and tests the resulting loss formula at every vertex. It also compares the vertex and edge charges with direct intersection counts at each root and checks the opposing-outcomes formula over all leaf pairs. The finite tests use vertex placements. The open-edge argument in Theorem~\ref{rooted} justifies passing to continuous regions.

For a fixed descendant subtree the Lean 4 file models each observation by its cost and a Boolean recording whether its region meets that subtree. By induction on permitted keep and erase decisions it proves that the minimum cost of forcing the branch is the sum of costs of the missing observations. The budget bound $B<C$ ensures that at least one observation survives. The file also checks the arithmetic of the two queries given the radial loss and gate bounds, the distance identity for a point projecting to a segment, and the zero case given membership in the common core. These are conditional statements for natural-valued distances, permitting doubled units for half-integral midpoints. The subtree geometry and the linear-time algorithm are proved in the text.

\end{document}